\documentclass[11pt]{article}
\usepackage{float}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
  \definecolor{publink}{rgb}{0.10,0.20,0.55}
  \definecolor{pubcite}{rgb}{0.00,0.40,0.20}
  \hypersetup{colorlinks=true,linkcolor=publink,urlcolor=publink,citecolor=pubcite,linktoc=page}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\adj}{adj}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}

\theoremstyle{plain}

\DeclareMathOperator{\pf}{pf}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Lap}{Lap}
\newcommand{\C}{\mathbb C}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Ext}{\mathrm{Ext}}                 % exterior algebra on e_0, ..., e_{2r-1} ("Ext")
\newcommand{\Pt}{\tilde P}                      % "Ptilde"
\newcommand{\Kt}{\tilde K}                      % "Ktilde"
\newcommand{\np}{\mathrm{np}}                   % partial pairing <.,.>_np
\newcommand{\Cpair}{C_{\mathrm{pair}}}          % "C_pair"

\title{A modular criterion for the Alon--Tarsi conjecture at orders $p + m$}
\author{Nils Juenemann\\ {\small\href{mailto:arxiv@nilsjuenemann.de}{\texttt{arxiv@nilsjuenemann.de}}}}
\date{December 5, 2026}
\hypersetup{pdftitle={A modular criterion for the Alon-Tarsi conjecture at orders p + m},pdfauthor={Nils Juenemann}}

\begin{document}
\maketitle

\begin{abstract}
Let $D_n$ be the coefficient of $\prod_{i,j=1}^n x_{ij}$ in $\det(X)^n$; the Alon--Tarsi conjecture states that $D_n \ne 0$ for
even $n$. For every odd $m \ge 3$ I construct a power series $\Phi_m$ with integer coefficients, independent of the prime $p$,
from a pairing associated with $m + 1$ indices, and show that for every prime $p > m$ the residue of $D_{p+m}/p^3$ modulo $p$ is
an explicit sum of factorials times the coefficients of $\Phi_m$ up to $z^{p+m}$. The integrality follows from an elementary
divisibility argument for pairings of exponentials. Moreover, $\Phi_m$ is D-finite for every odd $m$. A radial reduction by invariant theory expresses $\Phi_m$ through a source
$C_m$ whose required coefficients are $p$-integral, so the criterion can be evaluated from $C_m$ modulo $p$ with explicit integer
weights. In addition, every coefficient of the underlying kernel is a weighted Gaussian moment of a product of characteristic
polynomials. For $m = 3$ the series is $\Phi_3 = (1 - 2z)(1 + 4z^3)/(1 + z)^4$, and the criterion reproduces the residues of
$D_8$, $D_{10}$ and $D_{14}$.
\end{abstract}

\section{Introduction}\label{sec:introduction}

\subsection{Background}\label{subsec:background}

The sign of a Latin square is the product of the signs of its rows and columns read as
permutations, and the Alon--Tarsi conjecture \cite{AT} states that for even $n$ the numbers of Latin squares
of order $n$ with sign $+1$ and with sign $-1$ differ. Alon and Tarsi needed it for a statement on list colourings of
graphs, Huang and Rota \cite{HR} connected it with Rota's basis conjecture, and the survey of Friedman and McGuinness
\cite{FM} describes the main results. As in \cite[Section~1]{AT26} I use the form
\[
  D_n = [x_{11} x_{12} \cdots x_{nn}] \det(X)^n,
\]
so that $L_n^e - L_n^o = (-1)^{\binom n2} D_n$ by Janssen's identity \cite[Theorem~3.2]{Janssen}, and the conjecture for even $n$ is $D_n \ne 0$. It is
known for $n = p - 1$ (Glynn \cite[Theorem~3.2]{Glynn}) and $n = p + 1$ (Drisko \cite[Theorem~9]{Drisko97}), $p$ an odd
prime. Drisko's proof for $n = 2^r p$ \cite{Drisko98} relies on a doubling result of Zappa \cite{Zappa}, in which Glynn
found a gap \cite[pp.~394--395]{Glynn}, so it does not establish these orders \cite[p.~7]{SW12}. In \cite{AT26} I added the orders
$n = p + 3$ (for all primes $p < 10^6$ except $p = 59729$), the orders $n = p + 5$ (for all primes
$7 \le p \le 300000$ except $p = 4787$), in particular $26$, $94$ and $118$, and showed that $120$ is the
smallest even order for which the conjecture was still open \cite[Corollary~8.1]{AT26}.

For $n = p + m$ with $2 \le m < p$ one has $v_p(n!\,(n-1)!) = 2$, where $v_p$ is the exponent of the largest power of $p$
dividing an integer, and $D_n$ is divisible by $p^3$ \cite[Corollary~3.7]{SW12} (for odd
$m$ with $3 \le m < p$ this is also part of \cite[Corollary~7.3]{AT26}). The method of \cite{AT26} determines the residue $D_n / p^3 \bmod p$.
Its main tool is a pairing formula \cite[Theorem~7.4]{AT26}: a signed count of Latin rectangles with $m$ rows,
$A_{m-1}(N,1)$, equals $\langle P^N, Q^N \rangle / N!$ for two fixed polynomials $P$, $Q$ in $2^{m+1} - 1$ variables, one
for each nonempty subset of an index set of size $m + 1$; subsets of even size carry commuting variables, subsets
of odd size anticommuting ones. For $m = 5$ this pairing was evaluated in closed form \cite[Theorem~7.13]{AT26};
for $m = 7$ the concluding remarks of \cite{AT26} call the eight-index pairing ``the next challenge''.

\subsection{Results}\label{subsec:results}

The main result is a criterion that holds for every odd offset $m$ and every prime $p > m$ at once.

\begin{theorem}\label{thm:intro-criterion}
Let $m \ge 3$ be odd and $c = m!$. The power series $\Phi_m(z) = \sum_k \phi_{m,k} z^k$ of Section~\ref{subsec:scalar-criterion}, the
pairing of \cite{AT26} without the variable of the whole index set, has integer coefficients and does not depend on any prime,
and for every prime $p > m$
\[
  \frac{D_{p+m}}{p^3} \equiv \bigl((m-1)!\bigr)^2 \Bigl( \sum_{j=0}^{p-1} (-1)^j\, j!\, c^{-j}\, \phi_{m,m+1+j} - \frac{c^m}{m} \Bigr) \pmod p.
\]
In particular, if the right side is not $0$ modulo $p$, then $v_p(D_{p+m}) = 3$ and the Alon--Tarsi conjecture holds for
$n = p + m$.
\end{theorem}

The series $e^{m!\, z} \Phi_m(z)$ is the exponential generating function of the signed counts of Latin rectangles behind
$D_{p+m}$ (Lemma~\ref{lem:phi}). The integrality of $\Phi_m$ follows from an elementary divisibility argument for factorials
(Lemma~\ref{lem:exp-integrality}), and the proof of the congruence (Theorem~\ref{thm:scalar-criterion}) splits a sum of falling factorials
at $k = m$. For $m = 5$ this is the criterion of \cite[Theorem~7.14]{AT26}, where the integrality came from a closed form. New compared
with \cite{AT26} are the integrality for every odd $m$, which needs no closed form, and the evaluation described next. In
addition, $\Phi_m$ is D-finite for every odd $m$ (Proposition~\ref{prop:d-finite}). Every
even $n \ge 4$ that is not already covered by $p + 1$ has the form required here (Remark~\ref{rem:every-order}); whether the criterion
decides a given order depends on whether the residue vanishes. Theorem~\ref{thm:intro-criterion} and the results it rests on are
formalised in Lean and checked by the kernel (Section~\ref{sec:concluding}).

To evaluate the criterion one needs $\phi_{m,k}$ for $k \le p + m$ modulo $p$. The rest of the paper expresses these coefficients as
radial moments of a second object. I read the pairing as a Gaussian integral and integrate out everything that is not a pair variable. After
averaging over the distinguished index, the diagonal coefficients of the result are invariant under the contragredient action
of $\GL_{2r}$, $m = 2r - 1$, on the two antisymmetric matrices of pair variables, and on such invariants the pairing is the moment
functional $R_r$ of $r$ radii with weight $\Delta(\lambda)^4 \exp(-\sum \lambda_i)$. Removing three explicit exponential factors
leaves the \emph{source} $C_m$, a power series in two variables whose coefficients are polynomials in the radii. Its coefficients
of $t^a u^b$ with $a, b < 2p$ are $p$-integral, by a translation argument (Theorem~\ref{thm:box-integrality}). Hence the required
coefficients of $\Phi_m$ modulo $p$ are explicit $\mathbb F_p$-linear functions of $C_m$ modulo $p$, and the criterion becomes
\[
  \frac{D_{p+m}}{p^3} \equiv \frac{((m-1)!)^2}{Z_r}\, W_{m,p}\bigl(C_m^{\le p+m}\bigr) \pmod p
\]
with explicit integer weights and an integer $Z_r$ whose prime factors are at most $m + 1$ (Theorem~\ref{thm:criterion}). For $m = 3$
the source is $C_3 = (1 - 2tu)^3 + \lambda_1 tu (1 - 2tu)$, and $\Phi_3 = (1 - 2z)(1 + 4z^3)/(1 + z)^4$ gives the residues of
$D_8$, $D_{10}$ and $D_{14}$ (Section~\ref{sec:rem}). For every odd $m$, moreover, every coefficient of the kernel behind $C_m$ is a
weighted Gaussian moment of a product of $r$ characteristic polynomials (Theorem~\ref{thm:gaussian-matrix}).

Section~\ref{sec:ladder-pairing} recalls the pairing of \cite{AT26} and proves Theorem~\ref{thm:intro-criterion}, Sections~\ref{sec:symmetries}
and~\ref{sec:radial-reduction} reduce the pair variables to $r$ radii, Section~\ref{sec:canonical-kernel} splits off the source and proves
its integrality, and Section~\ref{sec:criterion} evaluates the criterion from the source. Section~\ref{sec:rem} treats $m = 3$,
Section~\ref{sec:concluding} discusses larger offsets and open questions, and Appendix~\ref{sec:gaussian} gives the Gaussian
matrix formula.
\section{The pairing and the scalar criterion}\label{sec:ladder-pairing}

Throughout, $m = 2r - 1 \ge 3$ is an odd offset and $I = \{0, 1, \dots, 2r - 1\}$ is an index set of size $m + 1$.

\subsection{The ladder congruence}\label{subsec:ladder-congruence}

For $k \ge 0$, $N \ge 0$ and an integer $a$ let $A_k(N, a)$ be the signed count of \cite[Section~7.1]{AT26}: the
sum of $\prod_i (-1)^{c(\sigma_i)} \det(aI + P_{\sigma_1} + \dots + P_{\sigma_k})$ over the $k$-tuples of
pairwise arc-disjoint derangements of $[N]$; here $k = m - 1$ and $a = 1$. Let $U_n = D_n/(n!\,(n-1)!)$ for even $n$ be the
normalised count of \cite{AT26}. The ladder congruence is \cite[Corollary~7.3]{AT26}.

\begin{proposition}\label{prop:ladder-congruence}
Let $m \ge 3$ be odd, $p > m$ prime and $n = p + m$. Then $p \mid A_{m-1}(n, 1)$ and
\[
  \frac{D_n}{p^3} \equiv \frac{(m-1)!}{m}\, \frac{A_{m-1}(n, 1)}{p}, \qquad
  \frac{U_n}{p} \equiv \frac{A_{m-1}(n, 1)}{m \cdot m! \cdot p} \pmod p.
\]
\end{proposition}

\begin{proposition}\label{prop:small-counts}
$A_{m-1}(0, 1) = 1$ and $A_{m-1}(N, 1) = 0$ for $1 \le N \le m$.
\end{proposition}

\begin{proof}
For $1 \le N < m$ the sum is empty: $m - 1$ pairwise arc-disjoint derangements give every vertex $m - 1$
distinct images different from itself, which needs $N \ge m$. For $N = m$ the identity and the $m - 1$
derangements fill the all-ones matrix $J_m$, and $\det(J_m) = 0$ (as in the proof of
\cite[Theorem~7.5]{AT26}).
\end{proof}

\subsection{The pairing}\label{subsec:pairing}

For every nonempty subset $B$ of $I$ there is a variable $z_B$: commuting ($y_B$) if $|B|$
is even, anticommuting ($\theta_B$) if $|B|$ is odd. Fix a total order of the nonempty subsets. For a
set partition $\tau$ of $I$ let $z^\tau$ be the product of its block variables in this order and $s(\tau)$
the sign of the permutation of $I$ obtained by writing the blocks in this order, each block
increasing. (This sign is called $\varepsilon(\tau)$ in \cite{AT26}.) The product
$s(\tau) z^\tau$ does not depend on the order of the blocks: swapping adjacent blocks $B$, $C$ changes both the sign of
the word and the product of the block variables by $(-1)^{|B||C|}$. Let $\mathrm{wt}(\tau) = \prod_{B \in \tau} m_{|B|}$ with
$m_k = (-1)^{k-1} (k-1)!$. Put
\begin{equation}\label{eq:ptilde-q}
  \Pt = -\sum_\tau \mathrm{wt}(\tau)\, s(\tau)\, z^\tau, \qquad Q = \sum_\tau s(\tau)\, z^\tau,
\end{equation}
both sums over all set partitions of $I$, and for $i \in I$ let $P_{(i)}$ be the part of $\Pt$ over the
partitions in which $\{i\}$ is not a block. $P = P_{(0)}$ is the polynomial of \cite[Section~7.2]{AT26}. All
monomials of $\Pt$ and $Q$ contain an even number of odd variables ($|I|$ is even), so they
commute with each other. A \emph{normal monomial} is a product $y^\alpha \theta_J$ of a monomial in the even variables and
the odd variables of a set $J$ of odd blocks in the fixed order. The bilinear pairing $\langle \cdot, \cdot \rangle$ on normal monomials is
\[
  \langle y^\alpha \theta_J, y^\beta \theta_{J'} \rangle = [\alpha = \beta]\, [J = J'] \prod_B \alpha_B!.
\]

The pairing formula is \cite[Theorem~7.4]{AT26} with $k = m - 1$.

\begin{theorem}\label{thm:pairing-formula}
For every $N \ge 0$, $\langle P^N, Q^N \rangle = N!\, A_{m-1}(N, 1)$.
\end{theorem}

It is convenient to pass to exponential generating functions. Let $t$, $u$ be commuting formal
variables and $z = tu$. Every partition monomial contains, for each index $k \in I$, exactly one variable $z_B$ with $k \in B$, so every
monomial of $P^N$ contains $N$ such variables and every monomial of $Q^M$ contains $M$. A nonzero pairing needs equal
monomials, hence $\langle P^N, Q^M \rangle = 0$ for $N \ne M$, and
\begin{equation}\label{eq:egf-pairing}
  \sum_N A_{m-1}(N, 1) \frac{z^N}{N!} = \sum_{N,M} \frac{t^N u^M \langle P^N, Q^M \rangle}{N!\, M!}
    =: \langle e^{tP}, e^{uQ} \rangle.
\end{equation}

\subsection{An integer series and the criterion}\label{subsec:scalar-criterion}

The variable $y_I$ of the whole index set occurs in only one monomial of $P$ and of $Q$, the one for the partition with a
single block, with the coefficients $m!$ (since $-m_{2r} = (2r - 1)!$) and $1$. Splitting it off leaves a power series with
integer coefficients, and the residue of $D_{p+m}/p^3$ becomes a finite sum of factorials times its coefficients. The
integrality is a general fact about pairings of exponentials.

\begin{lemma}\label{lem:exp-integrality}
Let $F$ and $G$ be polynomials with integer coefficients in the variables $z_B$ whose monomials all contain an even number of
odd variables. Assume that neither has a constant term or a monomial that consists of a single even variable. Then
$a!\, b!$ divides $\langle F^a, G^b \rangle$ for all $a, b \ge 0$, that is, $\langle e^{tF}, e^{uG} \rangle \in \Z[[t, u]]$.
\end{lemma}

\begin{proof}
The monomials of $F$ commute, so $e^{tF}$ is the product of the exponentials of the monomials of $F$, and the same holds
for $G$. A monomial that contains an odd variable squares to zero, so it occurs at most once in a nonzero product. The
coefficient of $t^a u^b$ is therefore a sum of terms given by multiplicities $a_\mu$ of the monomials $\mu$ of $F$ and $b_\rho$ of
the monomials $\rho$ of $G$. Up to sign and an integer factor, a term that pairs to a nonzero number is
\[
  \frac{M}{D_L D_R}, \qquad M = \prod_B \nu_B!, \quad D_L = \prod_\mu a_\mu!, \quad D_R = \prod_\rho b_\rho!,
\]
where $\nu_B$ is the common exponent of $y_B$ on the two sides. If $\mu$ has the exponent $e_{B\mu}$ in $y_B$, then
$\nu_B = \sum_\mu e_{B\mu} a_\mu$, and since multinomial coefficients are integers, $\nu_B!$ is divisible by
$\prod_\mu (e_{B\mu} a_\mu)!$ and hence by $\prod_\mu (a_\mu!)^{e_{B\mu}}$. A monomial with $a_\mu \ge 2$ contains no odd variable, so by
assumption its degree $\sum_B e_{B\mu}$ is at least $2$. Hence $D_L^2$ divides $M$, and in the same way $D_R^2$ divides $M$.
Comparing the exponent of each prime shows that $D_L D_R$ divides $\operatorname{lcm}(D_L^2, D_R^2)$, which divides $M$, so every term
is an integer.
\end{proof}

Put $\overline P = P - m!\, y_I$, $\overline Q = Q - y_I$ and
\begin{equation}\label{eq:phi}
  \Phi_m(z) = \sum_{k \ge 0} \frac{\langle \overline P^{\,k}, \overline Q^{\,k} \rangle}{(k!)^2}\, z^k = \sum_{k \ge 0} \phi_{m,k}\, z^k.
\end{equation}

\begin{lemma}\label{lem:phi}
$\Phi_m \in \Z[[z]]$, and
\[
  e^{m!\, z}\, \Phi_m(z) = \sum_{N \ge 0} A_{m-1}(N, 1)\, \frac{z^N}{N!}, \qquad
  \phi_{m,k} = \frac{(-m!)^k}{k!} \quad (0 \le k \le m).
\]
\end{lemma}

\begin{proof}
Every other set partition of $I$ has at least two blocks, so $\overline P$ and $\overline Q$ satisfy the assumptions of
Lemma~\ref{lem:exp-integrality}. By the same count as for $P$ and $Q$, $\langle \overline P^{\,a}, \overline Q^{\,b} \rangle = 0$ for $a \ne b$, so $\langle e^{t\overline P}, e^{u\overline Q} \rangle = \Phi_m(tu)$, and its coefficients are integers.
Since $y_I$ occurs in neither $\overline P$ nor $\overline Q$, the pairing factorises, and
$\langle e^{t\, m!\, y_I}, e^{u y_I} \rangle = \sum_k (m!\, tu)^k\, k!/(k!)^2 = e^{m!\, tu}$. Hence
$\langle e^{tP}, e^{uQ} \rangle = e^{m!\, z}\, \Phi_m(z)$, and \eqref{eq:egf-pairing} gives the identity. By
Proposition~\ref{prop:small-counts} its right side is $1 + O(z^{m+1})$, so $\Phi_m = e^{-m!\, z} + O(z^{m+1})$. The identity
determines $\Phi_m$, so $\Phi_m$ does not depend on the order of the subsets.
\end{proof}

The criterion follows by splitting the falling factorials of $N = p + m$ at $k = m$: the coefficients with $k \le m$ are
known, and every later term contains exactly one factor $p$.

\begin{theorem}\label{thm:scalar-criterion}
Let $m \ge 3$ be odd, $p > m$ prime and $c = m!$. Then
\[
  \frac{D_{p+m}}{p^3} \equiv \bigl((m-1)!\bigr)^2 \Bigl( \sum_{j=0}^{p-1} (-1)^j\, j!\, c^{-j}\, \phi_{m,m+1+j} - \frac{c^m}{m} \Bigr) \pmod p.
\]
The right side depends only on $\phi_{m,m+1}, \dots, \phi_{m,p+m}$ modulo $p$. If it is not $0$ modulo $p$, then $v_p(D_{p+m}) = 3$
and the Alon--Tarsi conjecture holds for $n = p + m$.
\end{theorem}

\begin{proof}
Put $N = p + m$ and $A = A_{m-1}(N, 1)$. Comparing the coefficients of $z^N$ in Lemma~\ref{lem:phi} gives
\[
  A = \sum_{k=0}^N (N)_k\, c^{N-k}\, \phi_{m,k}, \qquad (N)_k = \frac{N!}{(N-k)!}.
\]
For $k \le m$ Lemma~\ref{lem:phi} gives $(N)_k\, c^{N-k} \phi_{m,k} = (-1)^k \binom Nk c^N$, and since $m$ is odd,
\[
  \sum_{k=0}^m (-1)^k \binom Nk = (-1)^m \binom{N-1}{m} = -\frac{p\, (p+1) \cdots (p+m-1)}{m!}.
\]
The part of $A$ with $k \le m$ is $c^N$ times this sum. It is divisible by $p$, and after division by $p$ it is congruent to
$-c^N/m \equiv -c^{m+1}/m$ modulo $p$, by Fermat's theorem.
For $k = m + 1 + j$ with $0 \le j \le p - 1$ the falling factorial $(N)_k = (p + m) \cdots (p + 1)\, p\, (p - 1) \cdots (p - j)$
contains exactly one factor $p$, and $(N)_k/p \equiv c\, (-1)^j j! \pmod p$; moreover $c^{N-k} = c^{p-1-j} \equiv c^{-j}$. Since the
$\phi_{m,k}$ are integers (Lemma~\ref{lem:phi}), $p$ divides $A$ and
\[
  \frac{A}{p} \equiv c \Bigl( \sum_{j=0}^{p-1} (-1)^j\, j!\, c^{-j}\, \phi_{m,m+1+j} - \frac{c^m}{m} \Bigr) \pmod p.
\]
Proposition~\ref{prop:ladder-congruence} multiplies this by $(m-1)!/m$, and $c\, (m-1)!/m = ((m-1)!)^2$, which is prime to $p$.
\end{proof}

For $m = 5$ the series $\Phi_5$ is the series $H$ of \cite[Section~7.5]{AT26}, and Theorem~\ref{thm:scalar-criterion} is
\cite[Theorem~7.14]{AT26}; there the integrality of $H$ came from its closed form. Section~\ref{sec:rem} gives $\Phi_3$ in closed
form.

\begin{remark}\label{rem:every-order}
Every even $n \ge 4$ with $n - 1$ composite has the form $n = p + m$ required in Theorem~\ref{thm:scalar-criterion}: by Bertrand's
postulate there is a prime $p$ with $n/2 < p < n$, and $m = n - p$ is odd with $m < p$, and $m \ne 1$ since $n - 1$ is composite.
Hence the criterion excludes no even order that is not already covered by $p + 1$ \cite{Drisko97}; whether it decides a
given order depends on whether the residue vanishes.
\end{remark}

\subsection{Blocks and rows}\label{subsec:blocks-rows}

I call the variables of the
two-element sets \emph{pair variables}, those of the even sets of size at least $4$ \emph{high bosons}, those of the odd
sets of size at least $3$ \emph{high fermions}, and the $\theta_{\{i\}}$ \emph{singletons}.

The \emph{canonical pairs} are $\{2i-2, 2i-1\}$, numbered $i = 1, \dots, r$. Let $J_2 = \begin{psmallmatrix} 0 & 1\\ -1 & 0 \end{psmallmatrix}$ and
$\Lambda(\mathbf r) = \diag(r_1 J_2, \dots, r_r J_2)$ with $\mathbf r = (r_1, \dots, r_r)$. On $\Lambda(\mathbf r)$ the pair variable
$y_{2i-2, 2i-1}$ takes the value $r_i$ and all other pair variables vanish; I call this specialisation the \emph{canonical
layer}. Put $\lambda_i = r_i^2$ and $T = r_1 \cdots r_r = \pf(\Lambda(\mathbf r))$.

For the later sections a closed formula in which the pair blocks are summed is more useful than the
coefficients of single partition monomials. Call a block
of size different from $2$ a \emph{non-pair block}. For a set of pairwise disjoint non-pair blocks
$B_1, \dots, B_k$ (listed in the fixed order of the subsets) let $C = I \setminus (B_1 \cup \dots \cup B_k)$, let
$s(B_1, \dots, B_k; C)$ be the sign of the word $B_1, \dots, B_k, C$ (each block and $C$ increasing), and let
$Y_C$ be the principal submatrix of the antisymmetric matrix $Y = (y_{ij})$ on $C$, with $\pf(Y_\emptyset) = 1$ and
$\pf(Y_C) = 0$ for odd $|C|$.

\begin{lemma}\label{lem:pair-blocks}
\begin{align*}
  Q &= \sum s(B_1, \dots, B_k; C)\, \pf(Y_C)\, z_{B_1} \cdots z_{B_k},\\
  \Pt &= -\sum \Bigl( \prod_i m_{|B_i|} \Bigr) (-1)^{|C|/2}\, s(B_1, \dots, B_k; C)\, \pf(Y_C)\, z_{B_1} \cdots z_{B_k},
\end{align*}
both sums over all sets of pairwise disjoint non-pair blocks whose complement $C$ has even cardinality ($k = 0$
included). On the canonical
layer $Y = \Lambda(\mathbf r)$, $\pf(Y_C)$ is the product of the $r_q$ over the canonical pairs $q$
contained in $C$ if $C$ is a union of canonical pairs, and $0$ otherwise.
\end{lemma}

\begin{proof}
Group the set partitions $\tau$ of $I$ by their non-pair blocks; the pair blocks of $\tau$ form a
perfect matching $\pi$ of $C$. Since the order of the blocks does not matter, $s(\tau) z^\tau = s' z_{B_1} \cdots z_{B_k} \prod_{E \in \pi} y_E$, where
$s'$ is the sign of the word $B_1, \dots, B_k$ followed by the pairs of $\pi$ (the pair variables are even
and commute with everything). This sign is $s(B_1, \dots, B_k; C)$ times the sign of the word of $\pi$ as
a rearrangement of $C$, and the sum over $\pi$ of the latter times $\prod y_E$ is $\pf(Y_C)$. In $\Pt$ every
block contributes its factor $m_{|B|}$, and each of the $|C|/2$ pairs contributes $m_2 = -1$. On the
canonical layer the only nonzero entries of $Y_C$ are $y_{2q-2, 2q-1} = r_q$ for the canonical pairs $q$
inside $C$; so $\pf(Y_C) = 0$ unless $C$ is a union of canonical pairs, and then the only matching is the
one into canonical pairs, whose word in increasing order is $C$ itself (sign $+1$).
\end{proof}

On the canonical layer, which is all that the later sections use, I call the terms of Lemma~\ref{lem:pair-blocks} the
\emph{rows} of $\Pt$ and $Q$: there is one row for each set of pairwise disjoint non-pair blocks whose complement is a
union of canonical pairs, and its coefficient is an integer times a product of radii.
Throughout, the pairing will be applied with the left argument built from $\Pt$ (or $P$) and the
right argument from $Q$, and I distinguish the two sides by a prime: the left polynomial is written
in variables $z_B$, the right one in variables $z'_B$. The pairing contracts $z_B$ with $z'_B$.
\section{Symmetries of the pairing}\label{sec:symmetries}

The full linear group $\GL_{2r}$ acts on the pairing, while its definition shows only the symmetric group of the indices.
This action later reduces the pair variables to $r$ radii (Section~\ref{sec:radial-reduction}).

The next lemma writes $Q$ and $\Pt$ as top coefficients of exponentials. Let $\Ext$ be the exterior
algebra over $\C$ on $e_0, \dots, e_{2r-1}$, with $e_B = e_{b_1} \cdots e_{b_k}$ for $B = \{b_1 < \dots < b_k\}$, and
let $A$ be the (super)algebra of the variables $z_B$ over $\C$. In the ordinary tensor product $A \otimes \Ext$,
with $(a \otimes e)(a' \otimes e') = aa' \otimes ee'$, put, for constants $c_1, \dots, c_{2r}$,
\[
  X(c) = \sum_{B \ne \emptyset} c_{|B|}\, z_B \otimes e_B.
\]
The summands $X_B = c_{|B|} z_B \otimes e_B$ commute: exchanging $X_B$ and $X_C$ gives the sign $(-1)^{|B||C|}$ in both
tensor factors, since $z_B$ is odd exactly when $|B|$ is odd. Moreover $X_B^2 = 0$, since $e_B^2 = 0$.

\begin{lemma}\label{lem:top-coefficient}
The coefficient of $1 \otimes e_I$ in $\exp(X(c))$ is
\[
  \sum_\tau \Bigl( \prod_{B \in \tau} c_{|B|} \Bigr) s(\tau)\, z^\tau.
\]
Consequently
\begin{equation}\label{eq:top-coefficient}
  Q = [e_I] \exp(X(1)), \qquad \Pt = -[e_I] \exp(X(m)), \quad m = (m_1, \dots, m_{2r}).
\end{equation}
\end{lemma}

\begin{proof}
$\exp(X(c)) = \prod_B (1 + X_B)$. A product of distinct $X_B$ contributes to $e_I$ only if the
blocks are disjoint and cover $I$, that is, form a partition $\tau$. In the fixed order,
$X_{B_1} \cdots X_{B_k} = (\prod c)\, z^\tau \otimes e_{B_1} \cdots e_{B_k}$, and $e_{B_1} \cdots e_{B_k} = s(\tau) e_I$.
\eqref{eq:top-coefficient} is the case $c = 1$ and $c = m$ together with \eqref{eq:ptilde-q}.
\end{proof}

For $g \in \GL_{2r}(\C)$ let $\alpha_g$ be the algebra automorphism of $\Ext$ with $\alpha_g(e_i) = \sum_j g_{ij} e_j$;
then $\alpha_g(e_B) = \sum_{|C|=|B|} \det(g_{B,C})\, e_C$, where $g_{B,C}$ is the submatrix with rows $B$
and columns $C$, and $\alpha_g(e_I) = \det(g)\, e_I$. Define the linear substitution $g_*$ of the variables
by
\begin{equation}\label{eq:linear-substitution}
  (g_* z)_C = \sum_{|B| = |C|} \det(g_{B,C})\, z_B.
\end{equation}
It preserves the size of the index sets, hence parity. On the pair variables, written as the
antisymmetric matrix $Y = (y_{ij})$, it is $Y \mapsto g^T Y g$.

\begin{lemma}\label{lem:equivariance}
\begin{enumerate}[label=(\alph*)]
\item $Q(g_* z) = \det(g)\, Q(z)$ and $\Pt(g_* z) = \det(g)\, \Pt(z)$.
\item For polynomials $f$, $h$ in the variables, $\langle f(g_* z), h((g^{-T})_* z) \rangle = \langle f, h \rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:linear-substitution}, $\sum_C (g_* z)_C \otimes e_C = \sum_B z_B \otimes \alpha_g(e_B)$, so $X(c)$ evaluated at
$g_* z$ is $(\mathrm{id} \otimes \alpha_g)(X(c))$; since $\mathrm{id} \otimes \alpha_g$ is an algebra automorphism,
it commutes with $\exp$, and the $e_I$-coefficient is multiplied by $\det(g)$. By \eqref{eq:top-coefficient} this is the
claim.

(b) For each $k$, $g_*$ acts on the vector of degree-$k$ variables by the matrix $\Lambda^k(g)^T$, and
$(g^{-T})_*$ by $\Lambda^k(g^{-T})^T = \Lambda^k(g)^{-1}$, the inverse transpose. The pairing is the
bilinear form induced on the symmetric algebra of the even variables (the Fischer form,
$\langle y^\alpha, y^\beta \rangle = [\alpha = \beta]\, \alpha!$) and on the exterior algebra of the odd variables (the
determinant form, $\langle \theta_J, \theta_{J'} \rangle = [J = J']$) by the form for which the variables are
orthonormal. Induced forms are invariant under $(A, A^{-T})$ whenever the form on linear forms is.
\end{proof}

The pairing will mostly be used partially. Let the \emph{non-pair variables} be all $z_B$ with $|B| \ne 2$.
Every normal monomial is $y^\alpha w$ with $y^\alpha$ a monomial in pair variables and $w$ a normal
monomial in non-pair variables. For $f$ (left) and $h$ (right) define the partial pairing
\[
  \langle y^\alpha w, y^{\alpha'} w' \rangle_\np = y^\alpha y'^{\alpha'} \langle w, w' \rangle,
\]
where $y'_E$ are the pair variables of the right side, kept apart from the left ones $y_E$. It is
bilinear over the polynomials in pair variables, and $\langle f, h \rangle = \Cpair(\langle f, h \rangle_\np)$ with
$\Cpair(y^\alpha y'^{\alpha'}) = [\alpha = \alpha']\, \alpha!$. For the left polynomial $L \in \{P_{(i)}, \Pt\}$
put
\begin{equation}\label{eq:kernel}
  K_L(t, u; Y, Y') = \langle e^{tL}, e^{uQ} \rangle_\np = \sum_{N,M} \frac{t^N u^M \langle L^N, Q^M \rangle_\np}{N!\, M!},
\end{equation}
a formal power series in $t$, $u$ whose coefficients are polynomials in the entries of the two
antisymmetric matrices $Y$, $Y'$. Write $K^{(i)} = K_{P_{(i)}}$ and $\Kt = K_{\Pt}$. Let $\Kt_k$ be the part
of $\Kt$ coming from normal monomials with exactly $k$ singletons (the same $k$ on both sides,
otherwise the pairing vanishes).

\begin{corollary}\label{cor:kernel-equivariance}
\begin{enumerate}[label=(\alph*)]
\item $\Kt_k(t, u; g^T Y g, g^{-1} Y' g^{-T}) = \Kt_k(\det(g)\, t, \det(g)^{-1} u; Y, Y')$
  for every $g \in \GL_{2r}(\C)$ and every $k$.
\item For every $i \in I$ and $N \ge 0$, $\langle P_{(i)}^N, Q^N \rangle = \langle P^N, Q^N \rangle = N!\, A_{m-1}(N, 1)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) The partial pairing is invariant under $(g_*, (g^{-T})_*)$ acting on the non-pair
variables, with the pair variables as coefficients (Lemma~\ref{lem:equivariance}(b) applied coefficientwise), and
these substitutions preserve the number of singletons. Combining with Lemma~\ref{lem:equivariance}(a) on both sides,
$\langle \Pt^N, Q^M \rangle_\np$ evaluated at transformed pair variables equals $\det(g)^{N-M}$ times the original.

(b) Let $g$ be the permutation matrix with $g_{j, \sigma(j)} = 1$ of the transposition $\sigma = (0\ i)$.
Then $g_*$ maps every variable to plus or minus a variable of the same size, $(g_* z)_{\{j\}} = \pm \theta_{\{\sigma(j)\}}$,
and setting $\theta_i = 0$ after the substitution is the same as setting $\theta_0 = 0$ before it.
Hence $P_{(i)}(g_* z) = \det(g)\, P_{(0)}(z)$, while $Q(g_* z) = \det(g)\, Q(z)$, and $g^{-T} = g$. By
Lemma~\ref{lem:equivariance}(b),
$\langle P_{(i)}^N, Q^N \rangle = \langle P_{(i)}(g_* z)^N, Q((g^{-T})_* z)^N \rangle = \det(g)^{2N} \langle P^N, Q^N \rangle = \langle P^N, Q^N \rangle$,
since $\det(g)^{2N} = 1$. The last equality in (b) is Theorem~\ref{thm:pairing-formula}.
\end{proof}

Finally, a degree count. The \emph{degree in the index $k$} of a normal monomial is the number of its
variables $z_B$ with $k \in B$, counted with multiplicity.

\begin{lemma}\label{lem:kind-degrees}
Every monomial of $\Pt^N$ or $Q^N$ has degree $N$ in every index; hence $\langle P^N, Q^M \rangle = 0$ for $N \ne M$. For every $L$ as in
\eqref{eq:kernel}, every monomial $y^\alpha y'^{\alpha'}$ of $[t^a u^b] K_L$ has, in every index, degree at least $|a - b|$ and congruent to
$a + b$ modulo $2$, and every monomial $t^a u^b r^\gamma$ of $K_L(t, u; \Lambda(\mathbf r), \Lambda(\mathbf r))$ satisfies
\[
  \gamma_i \ge |a - b| \quad\text{and}\quad \gamma_i \equiv a + b \pmod 2 \qquad (i = 1, \dots, r).
\]
The same holds for the part of $K_L$ that comes from the normal monomials with a fixed set of singletons.
\end{lemma}

\begin{proof}
Each partition monomial has degree $1$ in every index. A nonzero pairing of normal monomials requires equal monomials,
hence equal degrees in every index. In the partial pairing the contracted parts $w$, $w'$ are equal, of degree $c$ in a given
index, say, so $y^\alpha y'^{\alpha'}$ has degree $(a - c) + (b - c)$ in this index with $0 \le c \le \min(a, b)$, which is at least
$|a - b|$ and congruent to $a + b$ modulo $2$. On the canonical layer only $y_{2i-2,2i-1}$ and $y'_{2i-2,2i-1}$ survive, and they
are the only surviving variables containing the index $2i - 2$, so $\gamma_i$ is the degree in this index.
\end{proof}
\section{The radial reduction of the pair variables}\label{sec:radial-reduction}

After all non-pair variables have been contracted, what remains is the pairing $\Cpair$ of
polynomials in the pair variables $Y$, $Y'$ of the two sides. On invariant polynomials $\Cpair$ is an explicit moment
functional of the squared radii (Lemma~\ref{lem:radial-evaluation}).

Let $e_1, \dots, e_r$ be the elementary symmetric polynomials in
$\lambda$, $\Delta_r(\lambda) = \prod_{i<j} (\lambda_i - \lambda_j)$, $\Delta_r^4 = \sum_\nu v_\nu \lambda^\nu$, and
\[
  Z_r = \sum_\nu v_\nu \prod_i \nu_i!, \qquad R_r(\lambda^\alpha) = \frac{1}{Z_r} \sum_\nu v_\nu \prod_i (\alpha_i + \nu_i)!,
\]
extended linearly. Since $\int_0^\infty \lambda^n e^{-\lambda}\, d\lambda = n!$, expanding $\Delta_r^4$ gives
$R_r(f) = Z_r^{-1} \int f\, \Delta_r^4 e^{-e_1}\, d\lambda$, the integral over the positive orthant.

Let $\GL(2r)$ act on pairs of antisymmetric matrices by $g.(Y, Y') = (g Y g^T, g^{-T} Y' g^{-1})$, and
call a polynomial $F(Y, Y')$ in the pair variables \emph{invariant} if $F(g.(Y, Y')) = F(Y, Y')$ for all $g$.
Write $p_k = \tr((Y Y')^k)$ for $k \ge 0$ (so $p_0 = 2r$), $P_k = \lambda_1^k + \dots + \lambda_r^k$ ($P_0 = r$),
$\Lap = \sum_E \frac{\partial}{\partial y_E} \frac{\partial}{\partial y'_E}$ (sum over the $r(2r-1)$ pairs $E$), and
$\Gamma(F, G) = \sum_E \frac{\partial F}{\partial y_E} \frac{\partial G}{\partial y'_E}$. On the symmetric polynomials in $\lambda$ let
\[
  L = \sum_i (\lambda_i \partial_i^2 + \partial_i) + 4 \sum_{i \ne j} \frac{\lambda_i \partial_i}{\lambda_i - \lambda_j}
\]
with $\partial_i = \partial/\partial\lambda_i$. $L$ maps symmetric polynomials to symmetric polynomials, since
$\lambda_i \partial_i h - \lambda_j \partial_j h$ is divisible by $\lambda_i - \lambda_j$ for symmetric $h$.

\begin{lemma}\label{lem:radial-evaluation}
Let $F$ be an invariant polynomial and
$h(\lambda) = F(\Lambda(\mathbf r), \Lambda(\mathbf r))$.
\begin{enumerate}[label=(\alph*)]
\item $F$ is a polynomial in $p_1, p_2, \dots$; on the canonical layer $p_k$ takes the value $2(-1)^k P_k$,
  so $h$ is a symmetric polynomial in $\lambda_1, \dots, \lambda_r$.
\item $\Lap F$ is invariant and $(\Lap F)(\Lambda(\mathbf r), \Lambda(\mathbf r)) = L h$.
\item $\Cpair(F) = R_r(h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Scalars $g = cI$ act on a monomial of bidegree $(a, b)$ by $c^{2a - 2b}$, so $F$ is a sum of
invariant bihomogeneous parts of bidegrees $(a, a)$. Such a part is, up to the factor $(a!)^2$, the
restitution ($Y_1 = \dots = Y_a = Y$, $Y'_1 = \dots = Y'_a = Y'$) of its polarisation, a multilinear invariant of
$(\Lambda^2 V)^{\otimes a} \otimes (\Lambda^2 V^*)^{\otimes a}$, $V = \C^{2r}$, which extends to an invariant linear form on
$V^{\otimes 2a} \otimes V^{*\otimes 2a}$ by composing with the antisymmetrisations. By the first fundamental theorem for
$\GL(V)$ in tensor form \cite[Chapter~9, Section~1.3]{Procesi}, such forms are spanned by the complete contractions of the $2a$ vector slots
with the $2a$ covector slots. Equivalently, by Schur--Weyl duality, every endomorphism of $V^{\otimes 2a}$ that commutes with
$\GL(V)$ is a linear combination of the permutations of the tensor factors. Each $Y_i$ has two vector slots and each $Y'_j$ two covector slots, so a
complete contraction, evaluated on $Y_1 \otimes \dots \otimes Y'_a$, is up to sign a product of traces of
alternating products $Y_{i_1} Y'_{j_1} Y_{i_2} Y'_{j_2} \cdots$, and its restitution is a product of $p_k$.
On the canonical layer $\Lambda(\mathbf r) \Lambda(\mathbf r) = -\diag(\lambda_1 I_2, \dots, \lambda_r I_2)$, which gives the value
of $p_k$.

(b) $\Lap$ is the Laplacian of the invariant bilinear form $\sum_E y_E y'_E = -\frac12 \tr(Y Y')$, so it
commutes with the action. For the restriction write $D(F) = (\Lap F)(\Lambda(\mathbf r), \Lambda(\mathbf r)) - L h$. Since
$\Lap(FG) = F \Lap G + G \Lap F + \Gamma(F, G) + \Gamma(G, F)$ and
$L(fg) = f L g + g L f + 2 \sum_i \lambda_i (\partial_i f)(\partial_i g)$, and since restriction to the canonical layer
is a ring homomorphism, $D(FG) = F D(G) + G D(F) + B(F, G)$ with a biderivation $B$. By (a) it therefore
suffices to check $D(p_k) = 0$ and $B(p_a, p_b) = 0$. With $A_E = e_{ij} - e_{ji}$ ($E = \{i < j\}$) one has
$\partial Y / \partial y_E = A_E$ and
\begin{equation}\label{eq:trace-identity}
  \sum_E \tr(A_E X A_E Z) = \tr(X Z^T) - \tr(X) \tr(Z)
\end{equation}
for all square matrices $X$, $Z$ of size $2r$ (from $\sum_{i<j} A_E \otimes A_E = \sum_{i,j} (e_{ij} \otimes e_{ij} - e_{ij} \otimes e_{ji})$).
Alternating products $Y Y' \cdots Y$ and $Y' Y \cdots Y'$ with an odd number of factors are antisymmetric.
Hence $\partial p_b / \partial y_E = -2b\, (Y' (Y Y')^{b-1})_{ij}$ and $\partial p_a / \partial y'_E = -2a\, ((Y Y')^{a-1} Y)_{ij}$, and
\[
  \Gamma(p_b, p_a) = 4ab \sum_{i<j} N_{ij} M_{ij} = 2ab \tr(N M^T) = -2ab\, p_{a+b-1}
\]
with $N = Y' (Y Y')^{b-1}$, $M = (Y Y')^{a-1} Y$. Differentiating $\partial p_k / \partial y'_E = k \tr(A_E (Y Y')^{k-1} Y)$
once more and applying \eqref{eq:trace-identity} (with $X = (Y Y')^s$, $Z = (Y' Y)^{k-1-s}$, and with $X = (Y Y')^{k-1}$, $Z = I$,
where $\tr(I) = 2r$) gives
\begin{equation}\label{eq:laplacian-power-sum}
  \Lap p_k = k \Bigl( (k - 2r)\, p_{k-1} - \sum_{s=0}^{k-2} p_s\, p_{k-1-s} \Bigr).
\end{equation}
On the radial side, $\partial_i P_k = k \lambda_i^{k-1}$ and
$\sum_{i \ne j} \lambda_i^k / (\lambda_i - \lambda_j) = \frac12 \sum_{s=0}^{k-1} (P_s P_{k-1-s} - P_{k-1})$, so
$L P_k = k \bigl( -k P_{k-1} + 2 \sum_{s=0}^{k-1} P_s P_{k-1-s} \bigr)$. Restricting \eqref{eq:laplacian-power-sum} with
$p_s \mapsto 2(-1)^s P_s$ gives $2(-1)^{k-1} k \bigl((k-2r) P_{k-1} - 2 \sum_{s=0}^{k-2} P_s P_{k-1-s}\bigr)$, and
$L(2(-1)^k P_k)$ is the same because the term $s = k-1$ of the last sum is $P_0 P_{k-1} = r P_{k-1}$. Hence
$D(p_k) = 0$. Further $\Gamma(p_a, p_b) + \Gamma(p_b, p_a)$ restricts to $8(-1)^{a+b} ab\, P_{a+b-1}$, which is
$2 \sum_i \lambda_i\, \partial_i(2(-1)^a P_a)\, \partial_i(2(-1)^b P_b)$; so $B(p_a, p_b) = 0$.

(c) By linearity assume that $F$ is bihomogeneous of bidegree $(a, a)$. Two degree recursions: for a monomial, $\Lap(y^\alpha y'^\beta) = \sum_E \alpha_E \beta_E\, y^{\alpha - e_E} y'^{\beta - e_E}$,
so $\Cpair(\Lap G) = a\, \Cpair(G)$ for every $G$ homogeneous of degree $a$ in $Y$. On the radial side let
$w = \Delta_r(\lambda)^4 e^{-e_1}$, so that $R_r(f) = Z_r^{-1} \int f w$. For symmetric $h$,
\[
  \sum_i \partial_i\bigl( \lambda_i (\partial_i h) w \bigr) = \Bigl( L h - \sum_i \lambda_i \partial_i h \Bigr) w,
\]
because $\partial_i \log w = -1 + 4 \sum_{j \ne i} 1/(\lambda_i - \lambda_j)$; the left side is a polynomial times
$e^{-e_1}$, and each term integrates to $0$ over the orthant (the factor $\lambda_i$ makes the boundary term at
$\lambda_i = 0$ vanish). Hence $R_r(L h) = \deg(h)\, R_r(h)$ for homogeneous $h$. Without integrals, this is the identity
$\mathcal I(\partial_i(\lambda_i q)) = \mathcal I(\lambda_i q)$ for every polynomial $q$, where $\mathcal I(\lambda^c) = \prod_i c_i!$
is the integral of $\lambda^c e^{-e_1}$ over the orthant and $Z_r R_r(f) = \mathcal I(\Delta_r^4 f)$; on a monomial $q = \lambda^c$
both sides are $(c_i + 1) \prod_j c_j!$. Now induct on the degree $a$ of
$F$ in $Y$: for $a = 0$, $F$ is constant and both sides of (c) agree; for $a \ge 1$, by (b) and induction,
$\Cpair(F) = \Cpair(\Lap F)/a = R_r((\Lap F)(\Lambda(\mathbf r), \Lambda(\mathbf r)))/a = R_r(L h)/a = R_r(h)$, since $h$ has
degree $a$.
\end{proof}

\begin{lemma}\label{lem:scaling}
If $f$ is homogeneous of degree $D$ in $\lambda$, then
\[
  R_r(e_1^k f) = (r(2r-1)+D)(r(2r-1)+D+1) \cdots (r(2r-1)+D+k-1)\, R_r(f),
\]
and $R_r(f \exp(-c z e_1)) = R_r(f)\, (1 + cz)^{-r(2r-1)-D}$ as formal power series in $z$.
\end{lemma}

\begin{proof}
Substituting $\lambda \mapsto \lambda/s$ in the integral gives
$\int f e^{-s e_1} \Delta_r^4\, d\lambda = s^{-(r(2r-1)+D)} \int f e^{-e_1} \Delta_r^4\, d\lambda$, since $\Delta_r^4$ has
degree $4 \binom r2 = 2r(r-1)$ and $d\lambda$ contributes $r$. Differentiate $k$ times at $s = 1$; the second
formula is the generating function of the first.
\end{proof}

\begin{lemma}\label{lem:normalising-constant}
$Z_r = \prod_{j=1}^r (2j)!\, (2j-2)!/2$. In particular every prime factor of $Z_r$ is at most $2r$.
\end{lemma}

\begin{proof}
$Z_r$ is the integral of $\Delta_r^4 \exp(-\sum \lambda)$ over the positive orthant, the Laguerre form of
Selberg's integral, obtained from \cite[(1.1)]{Selberg} by the substitution $t_i \mapsto t_i/\beta$ and the limit
$\beta \to \infty$ (see \cite[Section~3.1]{Selberg}), with exponent $0$ and $\gamma = 2$, which equals
$\prod_{j=0}^{r-1} \Gamma(1 + 2j)\, \Gamma(3 + 2j) / \Gamma(3)$. For $r \le 5$ the formula was also checked by
expanding $\Delta_r^4$ exactly.
\end{proof}

The marked kernel $K^{(0)}$ of \eqref{eq:kernel}, with $L = P = P_{(0)}$, is not invariant, because
the distinguished index $0$ breaks the symmetry. The diagonal coefficients of the average over all $2r$ choices are invariant,
and on the canonical layer all choices give the same radial value.

\begin{proposition}\label{prop:radial-formula}
For every $N \ge 0$,
\[
  \frac{A_{m-1}(N, 1)}{N!} = R_r\bigl( [t^N u^N]\, K^{(0)}(t, u; \Lambda(\mathbf r), \Lambda(\mathbf r)) \bigr).
\]
\end{proposition}

\begin{proof}
Let $H = \frac{1}{2r} \sum_{i \in I} K^{(i)}$. Setting $\theta_i = 0$ on the left keeps exactly the
normal monomials whose singleton mask avoids $i$, so
\[
  H = \sum_k \frac{2r - k}{2r}\, \Kt_k :
\]
the weight depends only on the number $k$ of singletons, which the linear substitutions $g_*$ preserve. By
Corollary~\ref{cor:kernel-equivariance}(a) the diagonal coefficients $[t^N u^N] H$ are therefore invariant in the sense of
Lemma~\ref{lem:radial-evaluation} (with $g$ replaced by $g^T$; the factor $\det(g)^{N-N}$ is $1$). For fixed $t$ and $u$
the kernel is only equivariant, and the determinant factors cancel exactly on the diagonal. By
Corollary~\ref{cor:kernel-equivariance}(b) and \eqref{eq:egf-pairing},
$\Cpair([t^N u^N] K^{(i)}) = A_{m-1}(N,1)/N!$ for every $i$, so $\Cpair([t^N u^N] H) = A_{m-1}(N,1)/N!$ as well.
Lemma~\ref{lem:radial-evaluation}(c) gives
\[
  A_{m-1}(N,1)/N! = R_r([t^N u^N] H(\Lambda(\mathbf r), \Lambda(\mathbf r))).
\]
It remains to see that every $K^{(i)}$ has the same radial value as $K^{(0)}$. The permutations of $I$ that permute the
canonical pairs as wholes, keeping or reversing the order inside each pair, act transitively on $I$. For such a permutation
$\sigma$ with $\sigma(0) = i$ and its permutation matrix $g$, as in the proof of Corollary~\ref{cor:kernel-equivariance}(b),
$K^{(i)}(t, u; g^T Y g, g^T Y' g) = K^{(0)}(\det(g)\, t, \det(g)\, u; Y, Y')$, and the factor $\det(g)^{N+M} = \pm 1$ on $[t^N u^M]$ is $1$
on the diagonal. Now $g^T \Lambda(\mathbf r) g = \Lambda(\mathbf r')$, where $\mathbf r'$ is $\mathbf r$ with its entries permuted and possibly
some signs changed. By Lemma~\ref{lem:kind-degrees} the diagonal coefficients contain only even powers of each $r_i$, so the
signs do not matter, and $R_r$ is symmetric.
\end{proof}
\section{The canonical kernel for every odd offset}\label{sec:canonical-kernel}

Throughout this section $m = 2r - 1 \ge 3$ is odd, the index set is $I = \{0, \dots, 2r - 1\}$, and the notation is that of
Section~\ref{sec:radial-reduction}. By Proposition~\ref{prop:radial-formula} everything about $A_{m-1}(N, 1)$ is contained in the
\emph{canonical kernel}
\[
  \mathcal K_m(t, u) = K^{(0)}\bigl(t, u; \Lambda(\mathbf r), \Lambda(\mathbf r)\bigr),
\]
a formal power series in $t$, $u$ whose coefficients are polynomials in the radii. After three explicit exponential
factors are split off, what remains is the \emph{normalised source} $C_m$, the object of the criterion in
Section~\ref{sec:criterion}.

\subsection{The normalised source}\label{subsec:normalised-source}

By Lemma~\ref{lem:pair-blocks} the rows of $P$ and $Q$ on the canonical layer are indexed by sets of pairwise disjoint
non-pair blocks whose complement $C$ is a union of canonical pairs. Three kinds of rows are special. The row
with no non-pair block ($C = I$) contains no non-pair variable; its coefficient is $\sigma_r T$ in $P$, where
$\sigma_r = -(-1)^r = (-1)^{r+1}$, and $T$ in $Q$. The row consisting of the whole index set ($C = \emptyset$) is
$m!\, y_I$ in $P$ (since $-m_{2r} = (2r - 1)!$) and $y_I$ in $Q$. A \emph{single high boson} is a row with one block $B$
and nothing else, so $B$ is a union of $h$ canonical pairs with $2 \le h \le r - 1$; its coefficients in $P$ and $Q$
are $-m_{2h} (-1)^{r-h} s(B; C) \prod_{q \subseteq C} r_q$ and $s(B; C) \prod_{q \subseteq C} r_q$, where $q$ runs over the
canonical pairs contained in $C$. The product of the two coefficients is $(2h - 1)!\, (-1)^{r-h} \prod_{q \subseteq C} \lambda_q$, and
summing over $B$ gives
\begin{equation}\label{eq:gm}
  g_m(\lambda) = \sum_{q=1}^{r-2} (-1)^q\, (m - 2q)!\, e_q(\lambda),
\end{equation}
with $q = r - h$ the number of canonical pairs outside $B$. For instance $g_3 = 0$, $g_5 = -6 e_1$,
$g_7 = -120 e_1 + 6 e_2$ and $g_9 = -5040 e_1 + 120 e_2 - 6 e_3$. The polynomial $g_m$ has integer coefficients and no
constant term.

\begin{lemma}\label{lem:normalised-source}
Let $P'$ and $Q'$ be $P$ and $Q$ on the canonical layer without the row of the whole index set and the row without
non-pair blocks, let $H_m = \langle e^{tP'}, e^{uQ'} \rangle_\np$, and let $C_m = e^{-tu\, g_m} H_m$. Then
\begin{enumerate}[label=(\alph*)]
\item $\mathcal K_m = \exp\bigl(m!\, tu + tu\, g_m + (\sigma_r t + u) T\bigr)\, C_m$;
\item for all $a, b \ge 0$ there is $c_{a,b} \in \Q[\lambda_1, \dots, \lambda_r]$ with $[t^a u^b]\, C_m = T^{|a-b|}\, c_{a,b}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The row without non-pair blocks is a scalar for the partial pairing, so it contributes the factor
$e^{\sigma_r tT} e^{uT}$. The variable $y_I$ occurs in no other row, so the pairing factorises, and
$\langle e^{t\, m!\, y_I}, e^{u y_I} \rangle = \sum_k (m!\, tu)^k k!/(k!)^2 = e^{m!\, tu}$. The definition of $C_m$ gives
the remaining factor.
(b) The proof of Lemma~\ref{lem:kind-degrees} applies to $P'$ and $Q'$, whose rows are rows of $P$ and $Q$: every
monomial of $[t^a u^b] H_m$ has, in every index, degree at least $|a - b|$ and congruent to $a + b$ modulo $2$. On the
canonical layer the degree in the two indices of the canonical pair $i$ is the exponent of $r_i$, so
$[t^a u^b] H_m \in T^{|a-b|} \Q[\lambda]$. Multiplication by $e^{-tu\, g_m}$ shifts $a$ and $b$ by the same amount.
\end{proof}

Part (b) is the \emph{charge balance} of the source: in the coefficient of $t^a u^b$ every radius occurs to at least
the power $|a - b|$. It gives the moment series of Section~\ref{sec:criterion} a factor $e_r^{|a-b|}$, which supplies the
factorial divisibility of Lemma~\ref{lem:moment-integrality}.

\subsection{Integrality in a box}\label{subsec:box-integrality}

The coefficients of $H_m$ have factorial denominators, and Lemma~\ref{lem:exp-integrality} does not apply in general to $P'$ and $Q'$: on the
canonical layer the single high bosons are monomials that consist of a single commuting variable. The next theorem shows that the exponential factor
$e^{-tu\, g_m}$ removes every denominator $p$ that can occur below $2p$. It is a general statement about pairings of
exponentials, and it rests on a translation identity: multiplication by a commuting variable is adjoint to the derivative,
so the terms that are a single commuting variable can be moved into a shift of the variables. Let $p$ be a prime, $R$ a
torsion-free commutative ring in which every integer prime to $p$ is invertible (below $R = \Z_{(p)}[r_1, \dots, r_r]$), and
$\mathcal A = R[x_1, \dots, x_k] \otimes \bigwedge(\theta_1, \dots, \theta_\ell)$ with the normal pairing
$\langle x^\nu \theta_J, x^{\nu'} \theta_{J'} \rangle = [\nu = \nu']\, [J = J'] \prod_j \nu_j!$, extended $R$-bilinearly; the pairings of
exponentials below have coefficients in $R \otimes \Q$.

\begin{theorem}\label{thm:box-integrality}
Let $P, Q \in \mathcal A$ be sums of even monomials, none of them constant. Let $\ell_j$ and $q_j$ be the coefficients of the
monomial $x_j$ in $P$ and $Q$, and $g_0 = \sum_j \ell_j q_j$. Then every coefficient of $t^a u^b$ with $0 \le a, b < 2p$ in
\[
  e^{-g_0 tu} \langle e^{tP}, e^{uQ} \rangle = e^{-g_0 tu} \sum_{a, b \ge 0} \frac{\langle P^a, Q^b \rangle}{a!\, b!}\, t^a u^b
\]
lies in $R$.
\end{theorem}

\begin{proof}
Write $\ell = (\ell_j)$, $q = (q_j)$, $P_0 = P - \ell \cdot x$ and $Q_0 = Q - q \cdot x$. On each exterior part of the pairing,
multiplication by $x_j$ is adjoint to $\partial/\partial x_j$, so $\langle e^{v \cdot x} f, h \rangle = \langle f, h(x + v) \rangle$ for a vector $v$ of
commuting formal variables, and likewise with the two sides exchanged. Applying this with $v = t\ell$ and then with
$v = uq$ gives
\begin{equation}\label{eq:translation}
  e^{-g_0 tu} \langle e^{tP}, e^{uQ} \rangle = \bigl\langle e^{t P_0(x + uq,\, \theta)},\, e^{u Q_0(x + t\ell,\, \theta)} \bigr\rangle.
\end{equation}
The translated monomials are even, so each exponential on the right is the product of the exponentials of its monomials,
and a monomial with an odd variable occurs at most once. A monomial on the left without odd variables has the form
$c\, t\, u^h x^\alpha$ with $c \in R$ and $|\alpha| + h \ge 2$, since $P_0$ has no constant term and no term that is a single $x_j$; on the
right the form is $c'\, u\, t^{h'} x^\beta$ with $|\beta| + h' \ge 2$.

Fix a term of the coefficient of $t^a u^b$ with $a, b < 2p$. Every monomial on the left contains $t$ exactly once, so the
multiplicities on the left add up to at most $a$, and those on the right to at most $b$. Hence each side has at most one
multiplicity $n \ge p$, and since $v_p(n!) = \lfloor n/p \rfloor \le 1$ for $n < 2p$, each side contributes at most one denominator
$p$. The pairing contributes the numerator $\prod_j \nu_j!$, where $\nu$ is the common exponent of the commuting variables.
If only the left side has a multiplicity $n \ge p$, of a monomial $c\, t\, u^h x^\alpha$, then $\alpha \ne 0$, because otherwise
$h \ge 2$ and $b \ge hn \ge 2p$; since $\nu \ge n\alpha$ coordinatewise, $p$ divides $\prod_j \nu_j!$. The case of the right side alone
is symmetric. If both sides have multiplicities $n, n' \ge p$, then $b \ge n' + hn$ and $a \ge n + h'n'$ force $h = h' = 0$, so
$|\alpha| \ge 2$ and $v_p(\prod_j \nu_j!) \ge \sum_j \lfloor n \alpha_j/p \rfloor \ge 2$. In all cases the term lies in $R$.
\end{proof}

The box cannot be enlarged in either direction. Take $R = \Z_{(p)}$, and $P = xy$, $Q = x + y$ with two commuting variables.
Then $g_0 = 0$, and \eqref{eq:translation} gives $\langle e^{txy}, e^{u(x+y)} \rangle = e^{tu^2}$, whose coefficient of $t^p u^{2p}$ is
$1/p! \notin R$; exchanging $P$ and $Q$ gives the coefficient $1/p!$ at $t^{2p} u^p$.

\begin{corollary}\label{cor:source-integrality}
Let $p$ be a prime. Then $c_{a,b} \in \Z_{(p)}[\lambda_1, \dots, \lambda_r]$ for all $a, b < 2p$. In particular, for
$p > m$ all coefficients $c_{a,b}$ with $a, b \le p + m$ are $p$-integral.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:box-integrality} with $R = \Z_{(p)}[r_1, \dots, r_r]$, the non-pair variables as the $x_j$ and $\theta_j$, and
$P'$, $Q'$ as $P$, $Q$. The rows are even, and $P'$, $Q'$ have no constant term. The monomials that are a single commuting variable are the single high bosons, so $g_0 = g_m$ by \eqref{eq:gm}. Hence
$T^{|a-b|} c_{a,b} \in \Z_{(p)}[r]$, and dividing by the monomial $T^{|a-b|}$ keeps the coefficients.
\end{proof}
\section{Evaluation from the source}\label{sec:criterion}

Theorem~\ref{thm:scalar-criterion} needs the coefficients $\phi_{m,k}$ with $k \le p + m$ modulo $p$. By the radial reduction they
are radial moments of the source $C_m$, and since the coefficients of $C_m$ that enter are $p$-integral
(Corollary~\ref{cor:source-integrality}), $C_m$ modulo $p$ suffices.

Recall $\mathcal M_r = Z_r R_r$, so that $\mathcal M_r(\lambda^\beta) = \sum_\nu v_\nu \prod_i (\beta_i + \nu_i)!$ is an integer; it is applied
coefficientwise to power series. By Lemma~\ref{lem:normalised-source} the source is a combination of the monomials
$\mu = t^a u^b T^{|a-b|} \lambda^\alpha$; let $V_m$ be the free $\Z$-module on them. For such a monomial, with $d = |a - b|$ and
$M = \max(a, b)$, put
\[
  H_\mu(z) = \sigma_r^{\max(b-a, 0)} \sum_{j, l \ge 0} \frac{\sigma_r^{\,j}\, \mathcal M_r\bigl(\lambda^\alpha e_r^{d+j} g_m^l\bigr)}{j!\,(j+d)!\,l!}\,
  z^{M+j+l},
\]
and extend $F \mapsto H_F$ linearly to $V_m \otimes \Q$. The definition extends to formal series
$F = \sum_{a,b} t^a u^b T^{|a-b|} f_{a,b}(\lambda)$ with $f_{a,b} \in \Q[\lambda_1, \dots, \lambda_r]$, such as $C_m$
(Lemma~\ref{lem:normalised-source}(b)): only the pairs $a, b \le k$ contribute to the coefficient of $z^k$, and each $f_{a,b}$ has
finitely many monomials. By the proof of
Lemma~\ref{lem:source-moment-sum} below, $H_\mu$ is $\mathcal M_r$ applied to the part of $e^{z g_m + (\sigma_r t + u) T} \mu$ with equal powers
of $t$ and $u$, written in $z = tu$. Because every radius occurs in $\mu$ to at least the power $d$, the factorials in the
denominator are absorbed by the radial moment.

\begin{lemma}\label{lem:moment-integrality}
$H_\mu(z) \in \Z[[z]]$ for every monomial $\mu = t^a u^b T^{|a-b|} \lambda^\alpha$.
\end{lemma}

\begin{proof}
Write $g_m = \sum_{\eta \ne 0} g_\eta \lambda^\eta$ with $g_\eta \in \Z$; there is no constant term. Then
$g_m^l/l! = \sum \prod_\eta (g_\eta^{a_\eta}/a_\eta!)\, \lambda^{\sum_\eta a_\eta \eta}$, the sum over the families $(a_\eta)$ with
$\sum_\eta a_\eta = l$. For each $\eta$ choose a coordinate $i(\eta)$ with $\eta_{i(\eta)} \ge 1$, and put $A_i = \sum_{i(\eta) = i} a_\eta$.
For an exponent $\nu$ of $\Delta_r^4$ the factorials in $\mathcal M_r$ have the arguments
$b_i = \alpha_i + d + j + \nu_i + \sum_\eta a_\eta \eta_i \ge d + j + A_i$. Since $r \ge 2$, the inequalities $b_1 \ge (j + d) + A_1$,
$b_2 \ge j + A_2$ and $b_i \ge A_i$ for $i \ge 3$ show that $\prod_i b_i!$ is divisible by $(j + d)!\, j! \prod_\eta a_\eta!$, because
$x!/(y_1! \cdots y_k!)$ is an integer for $x \ge y_1 + \dots + y_k$.
\end{proof}

\begin{lemma}\label{lem:source-moment-sum}
$H_{C_m} = Z_r\, \Phi_m$. For every $N$ the truncation $C_m^{\le N}$ of $C_m$ to $a, b \le N$ lies in $V_m \otimes \Q$, and
$[z^k]\, H_{C_m^{\le N}} = Z_r\, \phi_{m,k}$ for $0 \le k \le N$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:radial-formula} and Lemma~\ref{lem:normalised-source}(a),
\[
  \frac{A_{m-1}(N, 1)}{N!} = R_r\bigl([t^N u^N]\, e^{m!\, z + z g_m} e^{(\sigma_r t + u) T} C_m\bigr),
\]
and all factors except $e^{(\sigma_r t + u)T}$ and
$C_m$ depend on $t$ and $u$ only through $z = tu$. Hence only the \emph{diagonal part} of $C_m e^{(\sigma_r t + u)T}$ matters, the
terms with equal powers of $t$ and $u$. For a monomial $t^a u^b$ with $a \ge b$ and $d = a - b$, the diagonal part of
$t^a u^b e^{(\sigma_r t + u) T} = \sum_{i,k} \sigma_r^i T^{i+k} t^{a+i} u^{b+k}/(i!\, k!)$ consists of the terms $(i, k) = (j, j + d)$; for
$a < b$ it consists of the terms $(i, k) = (j + d, j)$. Since $T^{2(d+j)} = e_r^{d+j}$, in both cases the diagonal part of
$t^a u^b T^d e^{(\sigma_r t + u) T}$ is
\[
  \sigma_r^{\max(b-a, 0)} \sum_{j \ge 0} \sigma_r^{\,j}\, \frac{z^{M+j}\, e_r^{d+j}}{j!\, (j+d)!}.
\]
Expanding $e^{z g_m}$ (index $l$) and applying $\mathcal M_r$ gives $\sum_N Z_r\, A_{m-1}(N, 1)\, z^N/N! = e^{m!\, z} H_{C_m}(z)$, and
Lemma~\ref{lem:phi} gives $H_{C_m} = Z_r \Phi_m$. Monomials with $\max(a, b) > N$ contribute only to the coefficients of $z^k$ with
$k > N$.
\end{proof}

\begin{theorem}\label{thm:criterion}
Let $m = 2r - 1 \ge 3$ be odd, $p > m$ prime and $c = m!$, and for $F \in V_m \otimes \Z_{(p)}$ put
\[
  W_{m,p}(F) = \sum_{j=0}^{p-1} (-1)^j\, j!\, c^{\,p-1-j}\, [z^{m+1+j}]\, H_F - \frac{c^m}{m}\, [z^0]\, H_F.
\]
Then $W_{m,p}(F) \in \Z_{(p)}$ depends modulo $p$ only on $F$ modulo $p$, the truncation $C_m^{\le p+m}$ of $C_m$ to $a, b \le p + m$
lies in $V_m \otimes \Z_{(p)}$, and
\[
  \frac{D_{p+m}}{p^3} \equiv \frac{((m-1)!)^2}{Z_r}\, W_{m,p}\bigl(C_m^{\le p+m}\bigr) \pmod p.
\]
In particular, if $W_{m,p}(C_m^{\le p+m}) \not\equiv 0 \pmod p$, then $v_p(D_{p+m}) = 3$ and the Alon--Tarsi conjecture holds for
$n = p + m$.
\end{theorem}

\begin{proof}
The weights $(-1)^j j!\, c^{p-1-j}$ and $c^m/m$ are integers, since $m$ divides $m!$, and $F \mapsto H_F$ maps $V_m$ to $\Z[[z]]$ by
Lemma~\ref{lem:moment-integrality}. Hence $W_{m,p}$ is a $\Z_{(p)}$-linear map to $\Z_{(p)}$, and $W_{m,p}(pF) \equiv 0$. By
Corollary~\ref{cor:source-integrality} the coefficients $c_{a,b}$ with $a, b \le p + m < 2p$ are $p$-integral, so
$C_m^{\le p+m} \in V_m \otimes \Z_{(p)}$. By Lemma~\ref{lem:source-moment-sum} with $N = p + m$, $[z^k] H_{C_m^{\le N}} = Z_r \phi_{m,k}$ for
$k \le N$, in particular $[z^0] H_{C_m^{\le N}} = Z_r$. With $c^{p-1-j} \equiv c^{-j} \pmod p$ this gives
$W_{m,p}(C_m^{\le N}) \equiv Z_r \bigl( \sum_j (-1)^j j!\, c^{-j} \phi_{m,m+1+j} - c^m/m \bigr)$, and Theorem~\ref{thm:scalar-criterion} gives
the claim. Every prime factor of $Z_r$ is at most $2r = m + 1$ (Lemma~\ref{lem:normalising-constant}), so $p$ does not divide $Z_r$.
\end{proof}

Using $[z^0] H_F$ instead of the constant $Z_r$ keeps $W_{m,p}$ linear, so it can be evaluated term by term on the monomials
of $C_m$ modulo $p$.
\section{The case \texorpdfstring{$m = 3$}{m = 3}}\label{sec:rem}

For four indices the source can be written down by hand, and the criterion can be followed from the pairing to the
residues. Here $r = 2$, $g_3 = 0$ and $\sigma_2 = -1$, and $\lambda_1$ is the squared radius of the canonical pair $\{0, 1\}$, which
contains the distinguished index. The proof goes through the rows of Lemma~\ref{lem:pair-blocks} for four indices.

\begin{proposition}\label{prop:source-three}
$C_3(t, u) = (1 - 2tu)^3 + \lambda_1\, tu\, (1 - 2tu)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:pair-blocks}, the rows on the canonical layer other than the whole index set and the row without non-pair
blocks are of three kinds. A singleton $\{i\}$ with the three-element set $I \setminus \{i\}$ has the coefficients
$-m_1 m_3\, s = -2s$ in $\Pt$ and $s$ in $Q$; for $P = P_{(0)}$ only $i = 1, 2, 3$ occur. The singletons $\{2\}$, $\{3\}$ with the pair
$\{0, 1\}$ have the coefficients $-m_1^2 (-1)\, s\, r_1 = s\, r_1$ and $s\, r_1$. The remaining rows contain $\theta_{\{0\}}$ and
occur only in $Q$, so they pair to zero. Every surviving row is a product of two odd variables, so its square is zero, and two rows can
be used together only if they share no variable. Hence the pairing is a sum over sets of rows used on both sides, each row
contributing the product of its two coefficients times $tu$: the three rows with a three-element set use disjoint variables
and give $(1 - 2tu)^3$, and the row $\{2\}, \{3\}, \{0, 1\}$ contributes $\lambda_1 tu$ and is compatible only with the row of the
singleton $\{1\}$, which gives $\lambda_1 tu\, (1 - 2tu)$. Since $g_3 = 0$, this is $C_3$.
\end{proof}

Expanding $\Delta_2^4 = (\lambda_1 - \lambda_2)^4$ gives $Z_2 = 24$ and $R_2(e_2^j) = j!\,(j+2)!/2$, and Lemma~\ref{lem:scaling} gives
$R_2(\lambda_1 e_2^j) = \frac12 R_2(e_1 e_2^j) = (j + 3)\, R_2(e_2^j)$. Hence
\[
  \frac{R_2(e_2^j)}{(j!)^2} = \binom{j+2}{2}, \qquad \frac{R_2(\lambda_1 e_2^j)}{(j!)^2} = 3 \binom{j+3}{3}.
\]
Since $C_3$ depends only on $z = tu$, the diagonal part of $e^{(u - t)T} C_3$ is $C_3(z) \sum_j (-1)^j e_2^j z^j/(j!)^2$, and
Proposition~\ref{prop:radial-formula} with Lemma~\ref{lem:normalised-source}(a) gives
\[
  \sum_{N \ge 0} A_2(N, 1)\, \frac{z^N}{N!} = e^{6z} \Bigl( \frac{(1 - 2z)^3}{(1 + z)^3} + \frac{3z\, (1 - 2z)}{(1 + z)^4} \Bigr)
  = e^{6z}\, \frac{(1 - 2z)(1 + 4z^3)}{(1 + z)^4}.
\]
By Lemma~\ref{lem:phi}, $\Phi_3(z) = (1 - 2z)(1 + 4z^3)/(1 + z)^4$. Its coefficients are integers, and $\Phi_3 = e^{-6z} + O(z^4)$, as
the lemma requires. With $c = 6$, Theorem~\ref{thm:scalar-criterion} reads $D_{p+3}/p^3 \equiv 4\, (T_p - 72) \pmod p$ with
$T_p = \sum_{j=0}^{p-1} (-1)^j\, j!\, 6^{-j}\, \phi_{3,4+j}$, and gives the following residues.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$p$ & $n = p + 3$ & $A_2(n, 1)$ & $T_p \bmod p$ & $D_n/p^3 \bmod p$\\
\midrule
$5$ & $8$ & $-1\,088\,640$ & $4$ & $3$\\
$7$ & $10$ & $-80\,123\,904$ & $0$ & $6$\\
$11$ & $14$ & $-1\,635\,820\,572\,672$ & $5$ & $7$\\
\bottomrule
\end{tabular}
\end{center}
They agree with Proposition~\ref{prop:ladder-congruence} applied to the counts $A_2(n, 1) = n!\, [z^n]\, e^{6z} \Phi_3(z)$, and with the values that follow from $U_n = (-1)^{\binom n2} \mathrm{AT}(n)$ and the Alon--Tarsi constants in
\cite[Table~1]{AT1116}.
\section{Concluding remarks}\label{sec:concluding}

The criterion decides only whether $p^4$ divides $D_{p+m}$. If it does, the criterion is inconclusive for $n = p + m$; a further
$p$-adic digit or a different prime may still decide the order. For $m = 3$ this happens at $n = 59732 = 59729 + 3$, and for
$m = 5$ at $p = 4787$, the only such prime below $300\,000$ \cite[Section~9]{AT26}.

For $m \ge 5$ the source has to be computed; for $m = 5$, \cite[Section~7.5]{AT26} evaluates $\Phi_5$ directly from the
pairing. For eight indices every row without singletons is at most quadratic in the
high variables, by Lemma~\ref{lem:pair-blocks}, since three pairwise disjoint blocks of size at least $3$ do not fit into
$2r = 8$ indices; then the non-pair variables can be integrated out in closed form. For ten indices the first obstruction is
the singleton-free type $4 + 3 + 3$, a coupling of high bosons and high fermions, and from twelve indices on the type
$4 + 4 + 4$ gives a cubic term in the high bosons. No finite set of offsets suffices for all orders. For odd $M \ge 1$ and
$t \ge 1$ the number $n = t\, (M + 4)! + M + 3$ is even, and every $n - m$ with $m \in \{-1, 1, 3, \dots, M\}$ is composite:
$M + 3 - m$ lies between $3$ and $M + 4$, divides both summands and is smaller than $n - m$.

The series $\Phi_m$ has a structural property for every $m$, which needs neither the radial reduction nor the source.

\begin{proposition}\label{prop:d-finite}
For every odd $m \ge 3$ the series $\Phi_m$ is D-finite: it satisfies a linear differential equation with polynomial
coefficients. Equivalently, $A_{m-1}(N, 1)$ satisfies a linear recurrence in $N$ with polynomial coefficients.
\end{proposition}

\begin{proof}
D-finite power series in several variables form an algebra, and Hadamard products and diagonals of D-finite series are
D-finite \cite[Proposition~2.3 and Theorem~2.7]{Lipshitz89}. Directly from the definition, $e^F$ is D-finite for every
polynomial $F$, and so is the Euler series $E(x) = \sum_{q \ge 0} q!\, x^q$, since $x^2 E' = (1 - x) E - 1$. Let $y$ be the even
variables $y_B$, $B \ne I$, and for a set $J$ of odd blocks let $F_J(s, y)$ and $G_J(s, y)$ be the coefficients of the normal
monomials $\theta_J$ in $e^{s \overline P}$ and $e^{s \overline Q}$. The part $\overline P_0$ of $\overline P$ without odd variables commutes
with $\overline P - \overline P_0$, which is nilpotent, so $e^{s \overline P} = e^{s \overline P_0}\, e^{s (\overline P - \overline P_0)}$ with a polynomial as
second factor. Hence $F_J$, and in the same way $G_J$, is D-finite, and so is the Hadamard product
\[
  H(s, y) = \sum_J F_J \odot G_J \odot \Bigl( \frac{1}{1 - s} \prod_B E(y_B) \Bigr)
\]
in all variables. By the definition of the pairing, the sum of the coefficients of $s^k y^\alpha$ in $H$ over all $\alpha$ is
$\langle \overline P^{\,k}, \overline Q^{\,k} \rangle/(k!)^2 = \phi_{m,k}$. Every monomial of $\overline P$ is a product of distinct block variables, so
$\overline P^{\,k}$ has degree at most $k$ in each $y_B$. Hence $\phi_{m,k}$ is the coefficient of $s^k \prod_B y_B^k$ in
$H \prod_B (1 - y_B)^{-1}$, and $\Phi_m$ is the complete diagonal of this D-finite series. By Lemma~\ref{lem:phi},
$e^{m!\, z}\, \Phi_m$ is the exponential generating function of $A_{m-1}(N, 1)$. Multiplication by $e^{\pm m!\, z}$ preserves
D-finiteness, and dividing a sequence by $N!$ preserves P-recursiveness, so the two statements are equivalent.
\end{proof}

This argument is a signed analogue of Gessel's proof of P-recursiveness for the number of $k \times n$ Latin rectangles
\cite{Gessel87}.

The proof gives no useful bound on the order and the degree of a differential equation for $\Phi_m$. For $m = 3$ the series is rational (Section~\ref{sec:rem}), and for $m = 5$ an
inhomogeneous equation of order one is known explicitly \cite[Theorem~7.13]{AT26}. It would be interesting to find such
equations effectively for $m \ge 7$: a recurrence for $\phi_{m,k}$, with enough initial values, evaluates the criterion without
the source, as long as its leading coefficient is a unit modulo $p$ at the indices $k \le p + m$ that occur.

\paragraph{Formalisation.}
Theorem~\ref{thm:scalar-criterion} and everything it rests on are formalised in Lean~4 \cite{Lean4}, version 4.34.0, with
Mathlib \cite{mathlib}, release v4.34.0, and checked by the kernel: Propositions~\ref{prop:ladder-congruence}
and~\ref{prop:small-counts}, Theorem~\ref{thm:pairing-formula} (the first and the third come from the formalisation of
\cite{AT26}), and Lemmas~\ref{lem:exp-integrality} and~\ref{lem:phi}. Also formalised are Remark~\ref{rem:every-order},
Lemma~\ref{lem:scaling}, Lemma~\ref{lem:normalising-constant} for $r = 4$, Lemma~\ref{lem:moment-integrality}, the last step of
the proof of Theorem~\ref{thm:criterion} (the congruence from the conclusion of Lemma~\ref{lem:source-moment-sum}), the
derivation of the table of Section~\ref{sec:rem} from the closed form of $\Phi_3$, and the arithmetic of the larger offsets.
Lemma~\ref{lem:radial-evaluation} is formalised as well, over every field of characteristic zero. The first fundamental theorem of
invariant theory, which is not available in Mathlib, enters there through a formal proof of Schur--Weyl duality
\cite{ATLAS}, and the integration by parts in part~(c)
through its algebraic form for the factorial moments. The other statements are proved on paper only. The sources are
available at \url{https://github.com/totallyunknown/alon-tarsi-p-plus} (tag \texttt{p-plus-m-v1}); \texttt{lake build} in its
directory \texttt{lean} checks these proofs.

\appendix
\section{A Gaussian matrix formula}\label{sec:gaussian}

This appendix is not needed for the criterion. It gives a second description of $\mathcal K_m$, which replaces all $2^{2r} - 1$ variables by a matrix of Gaussian variables. Let
$\mathbb E$ denote the Gaussian moment functional on polynomials in independent variables $X_{\alpha\beta}$:
$\mathbb E[\prod X_{\alpha\beta}^{k_{\alpha\beta}}] = \prod \mu_{k_{\alpha\beta}}$ with $\mu_k = (k - 1)!!$ for even $k$ (so $\mu_0 = 1$) and $\mu_k = 0$ for odd
$k$. The determinant of an empty matrix is $1$. Let $J$ be the all-ones matrix of the size of $X$.

\begin{theorem}\label{thm:gaussian-matrix}
Let $a, b \ge 0$, $d = |a - b|$, and let $X$ be the $a \times b$ matrix of the variables $X_{\alpha\beta}$. Put
$\Delta_i = \det(X^T X - \lambda_i I_b)$ and $\Delta_* = \det((X - J)^T X - \lambda_1 I_b)$ if $a \ge b$, and
$\Delta_i = \det(X X^T - \lambda_i I_a)$ and $\Delta_* = \det((X - J) X^T - \lambda_1 I_a)$ if $a < b$. Then
\[
  [t^a u^b]\, \mathcal K_m = \frac{(-1)^{a + r \max(a-b, 0)}\, T^d}{a!\, b!}\;
  \mathbb E\Bigl[ \prod_{\alpha, \beta} (1 + X_{\alpha\beta})\; \Delta_* \prod_{i=2}^r \Delta_i \Bigr].
\]
In particular, for $a = b = N$,
\[
  [t^N u^N]\, \mathcal K_m = \frac{(-1)^N}{(N!)^2}\, \mathbb E\Bigl[ \prod_{\alpha, \beta} (1 + X_{\alpha\beta})\,
  \det\bigl((X - J) X^T - \lambda_1 I_N\bigr) \prod_{i=2}^r \det\bigl(X X^T - \lambda_i I_N\bigr) \Bigr].
\]
\end{theorem}

For $a = b$ the two cases agree, since $\det(A^T B - \lambda I) = \det(A B^T - \lambda I)$ for square matrices $A$, $B$; the
special case is written in the second form.

The proof uses one exterior algebra per factor (a ``replica'') and the following count for a single canonical pair.

\begin{lemma}\label{lem:one-pair}
Let $a, b \ge 0$, $d = |a - b|$, let $A$, $A'$ be $a \times b$ matrices and $\rho$ a scalar in a commutative $\Q$-algebra.
In the ordinary tensor product of the exterior algebras on $x_1, x'_1, \dots, x_a, x'_a$ and on $y_1, y'_1, \dots, y_b, y'_b$,
the coefficient of $\prod_\alpha x_\alpha x'_\alpha \otimes \prod_\beta y_\beta y'_\beta$ in
\[
  \exp\Bigl( \sum_{\alpha, \beta} \bigl(A_{\alpha\beta}\, x_\alpha \otimes y_\beta + A'_{\alpha\beta}\, x'_\alpha \otimes y'_\beta\bigr)
  - \rho \sum_\alpha x_\alpha x'_\alpha \otimes 1 + \rho \sum_\beta 1 \otimes y_\beta y'_\beta \Bigr)
\]
is $(-1)^{a-b} \rho^d \det(A^T A' - \rho^2 I_b)$ if $a \ge b$ and $\rho^d \det(A A'^T - \rho^2 I_a)$ if $a < b$.
\end{lemma}

\begin{proof}
All summands of the exponent are even, commute and square to zero, so the exponential is the product of the factors
$1 + (\text{summand})$. A product of summands that gives the top monomial covers a set $S$ of $k$ indices $\alpha$ and a
set $T$ of $k$ indices $\beta$ by cross terms, through bijections $\sigma, \tau\colon S \to T$ for the unprimed and the primed
variables, and covers the other indices by the $\rho$-terms. Since $x_\alpha x'_\alpha$ is even,
$\prod_{\alpha \in S} (x_\alpha \otimes y_{\sigma\alpha})(x'_\alpha \otimes y'_{\tau\alpha}) = \prod_{\alpha \in S} x_\alpha x'_\alpha \otimes \prod_{\alpha \in S} y_{\sigma\alpha} y'_{\tau\alpha}$, and
reordering the second factor into $\prod_{\beta \in T} y_\beta y'_\beta$ costs $\sgn \sigma \sgn \tau$. The coefficient is therefore
\[
  \sum_{k} (-\rho)^{a-k} \rho^{b-k} \sum_{|S| = |T| = k} \det A_{S,T} \det A'_{S,T}.
\]
For $a \ge b$ the prefactor is $(-1)^{a-b} \rho^d (-\rho^2)^{b-k}$, and by the Cauchy--Binet formula the inner sum over $S$
is the principal minor of $A^T A'$ on $T$; the expansion of $\det(A^T A' - \rho^2 I_b)$ into principal minors gives the
claim. The case $a < b$ is the same with the prefactor $\rho^d (-\rho^2)^{a-k}$ and the principal minors of $A A'^T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian-matrix}]
Take $a$ copies of the exterior algebra of Section~\ref{sec:symmetries}, all inside one exterior algebra $E$ on generators
$\xi_{\alpha i}$ ($1 \le \alpha \le a$, $i \in I$), and $b$ copies inside $E'$ on generators $\eta_{\beta i}$; write $\xi_{\alpha, B}$ and
$\eta_{\beta, B}$ for the products over $i \in B$ in increasing order. By Lemma~\ref{lem:top-coefficient}, and since $P = P_{(0)}$ is
$\Pt$ with $\theta_{\{0\}} = 0$,
\[
  P^a = (-1)^a\, [\Xi] \exp\Bigl( \sum_{B \ne \{0\}} m_{|B|}\, z_B \otimes \sum_\alpha \xi_{\alpha, B} \Bigr), \qquad
  Q^b = [\Xi'] \exp\Bigl( \sum_{B} z_B \otimes \sum_\beta \eta_{\beta, B} \Bigr),
\]
with $\Xi = \prod_\alpha \xi_{\alpha, I}$ and $\Xi' = \prod_\beta \eta_{\beta, I}$: the summands for different copies commute, and
$\xi_{\alpha, I}$ is even, so the top coefficient of the product is the product of the top coefficients. Extend the partial
pairing to coefficients in $E$ and $E'$, with values in the ordinary tensor product $E \otimes E'$. For a single
non-pair variable $z_B$ with coefficients $\omega$ on the left and $\omega'$ on the right, of the parity of $|B|$,
$\langle e^{z_B \otimes \omega}, e^{z_B \otimes \omega'} \rangle = \sum_k k!\, (\omega \otimes \omega')^k/(k!)^2 = e^{\omega \otimes \omega'}$ if $z_B$ is even,
and $1 + \omega \otimes \omega' = e^{\omega \otimes \omega'}$ if it is odd; expanding over the variables in the fixed order, the pairing of the
two exponentials is the product of these factors, which commute. The pair variables stay as coefficients.

Put $v_{\alpha\beta i} = \xi_{\alpha i} \otimes \eta_{\beta i}$. These elements commute and square to zero, and
$\xi_{\alpha, B} \otimes \eta_{\beta, B} = \prod_{i \in B} v_{\alpha\beta i}$. With $U_{\alpha\beta} = \sum_i v_{\alpha\beta i}$ the sum over all
blocks of size $k$ of these products is $U_{\alpha\beta}^k/k!$, so
\[
  \sum_{B \ne \emptyset} m_{|B|} \prod_{i \in B} v_{\alpha\beta i} = \sum_{k \ge 1} \frac{(-1)^{k-1}}{k}\, U_{\alpha\beta}^k = \log(1 + U_{\alpha\beta}).
\]
The non-pair blocks omit the pairs, which contribute $m_2 U_{\alpha\beta}^2/2$, and on the left the singleton $\{0\}$.
Hence the contraction of the non-pair variables is
\[
  \prod_{\alpha, \beta} (1 + U_{\alpha\beta})\, e^{U_{\alpha\beta}^2/2} \cdot \exp\Bigl(-\sum_{\alpha, \beta} v_{\alpha\beta 0}\Bigr)
  = \mathbb E\Bigl[ \prod_{\alpha, \beta} (1 + X_{\alpha\beta}) \exp\Bigl( \sum_{\alpha, \beta, i} (X_{\alpha\beta} - [i = 0])\, v_{\alpha\beta i} \Bigr) \Bigr],
\]
by $\mathbb E[(1 + X) e^{UX}] = (1 + U) e^{U^2/2}$ for a nilpotent $U$ (expand and use $\mu_{2k} = (2k)!/(2^k k!)$).
On the canonical layer the pair variables add $-\sum_i r_i \sum_\alpha \xi_{\alpha, 2i-2}\, \xi_{\alpha, 2i-1}$ on the left (the
factor $m_2 = -1$) and $\sum_i r_i \sum_\beta \eta_{\beta, 2i-2}\, \eta_{\beta, 2i-1}$ on the right. The exponent is now a sum of $r$
commuting even parts, one for each canonical pair, and $\Xi = \prod_i \prod_\alpha \xi_{\alpha, 2i-2}\, \xi_{\alpha, 2i-1}$, similarly
for $\Xi'$. Hence the top coefficient is the product over $i$ of the coefficients of Lemma~\ref{lem:one-pair} with
$\rho = r_i$, $A' = X$, and $A = X$ except for the pair containing $0$, where $A = X - J$. With
$[t^a u^b]\, \mathcal K_m = \langle P^a, Q^b \rangle_\np/(a!\, b!)$ this is the theorem.
\end{proof}

For the moment functional only the symmetrisation in $\lambda$ matters, because $R_r$ is symmetric. It has a closed form
without the distinguished index. Let $\operatorname{Sym}$ be the average over the $r!$ permutations of $\lambda_1, \dots, \lambda_r$.

\begin{corollary}\label{cor:symmetric-gaussian}
Let $f_0 = 1$, $f_k = (k - 1)!!$ for even $k \ge 2$ and $f_k = k!!$ for odd $k$, and define a linear functional on
polynomials in the $X_{\alpha\beta}$ by
\[
  \mathcal G_r\Bigl( \prod X_{\alpha\beta}^{k_{\alpha\beta}} \Bigr) = \Bigl( \prod f_{k_{\alpha\beta}} \Bigr) \Bigl( 1 - \frac{\chi(k)}{2r} \Bigr),
  \qquad \chi(k) = \sum_{k_{\alpha\beta} \text{ even}} k_{\alpha\beta} + \#\{(\alpha, \beta) : k_{\alpha\beta} \text{ odd}\}.
\]
With $H_N = \prod_{i=1}^r \det(X X^T - \lambda_i I_N)$ for an $N \times N$ matrix $X$,
\[
  \operatorname{Sym} [t^N u^N]\, \mathcal K_m = \frac{(-1)^N}{(N!)^2}\, \mathcal G_r(H_N), \qquad
  A_{m-1}(N, 1) = \frac{(-1)^N}{N!}\, R_r\bigl(\mathcal G_r(H_N)\bigr).
\]
\end{corollary}

\begin{proof}
Let $M_i = X X^T - \lambda_i I_N$ and $w = X \mathbf 1$. Since $(X - J) X^T = X X^T - \mathbf 1 w^T$, the matrix determinant
lemma gives $\det((X - J) X^T - \lambda_i I_N) = \det M_i - w^T \adj(M_i) \mathbf 1$. The derivative of $\det M_i$ in
the direction $J$ is $\tr(\adj(M_i)(\mathbf 1 w^T + w \mathbf 1^T)) = 2 w^T \adj(M_i) \mathbf 1$, as $\adj(M_i)$ is symmetric. Hence, with
$D = \sum_{\alpha, \beta} \partial/\partial X_{\alpha\beta}$, the distinguished determinant is $\det M_i - \frac12 D \det M_i$. Averaging over
the position of the distinguished index among the $r$ factors and using the Leibniz rule gives
$\operatorname{Sym}[t^N u^N]\, \mathcal K_m = (-1)^N (N!)^{-2}\, \mathbb E[\prod (1 + X_{\alpha\beta})\, (H_N - D H_N/(2r))]$. Finally
$\mathbb E[(1 + X) X^k] = f_k$, and $\mathbb E[(1 + X)\, k X^{k-1}]$ is $k f_k$ for even $k$ and $f_k$ for odd $k$, which gives the
functional $\mathcal G_r$. The second formula follows from Proposition~\ref{prop:radial-formula}, since $R_r$ is symmetric.
\end{proof}

Each $X_{\alpha\beta}$ occurs in $H_N$ with degree at most $2r$, since the coefficients of $\det(X X^T - \lambda I_N)$ are sums of
squares of minors of $X$. The formulas hold over $\Q$; for $a \ge p$ or $b \ge p$ the factorials in the denominators prevent a direct reduction modulo $p$.

I checked Theorem~\ref{thm:gaussian-matrix} by computer, modulo a prime at random radii, against the coefficients of $\mathcal K_m$
obtained from the pairing: for $r = 2$ with $a, b \le 6$, for $r = 3$ with $a, b \le 4$, for $r = 4$ with $a, b \le 2$ and for
$r = 5$ with $a, b \le 1$.

\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript. The author critically
reviewed the mathematical arguments and references, cross-checked the computer-assisted results as described in
Sections~\ref{sec:rem} and~\ref{sec:concluding} and Appendix~\ref{sec:gaussian}, and takes full responsibility for the
content.

{\small\raggedright

}

\begin{thebibliography}{10}

\bibitem{AT}
Noga Alon and Michael Tarsi.
\newblock Colorings and orientations of graphs.
\newblock {\em Combinatorica}, 12(2):125--134, 1992.
\newblock \href {https://doi.org/10.1007/BF01204715}
  {\path{doi:10.1007/BF01204715}}.

\bibitem{Lean4}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {L}ean 4 theorem prover and programming language.
\newblock In {\em Automated Deduction -- CADE 28}, volume 12699 of {\em Lecture
  Notes in Computer Science}, pages 625--635. Springer, 2021.
\newblock \href {https://doi.org/10.1007/978-3-030-79876-5_37}
  {\path{doi:10.1007/978-3-030-79876-5_37}}.

\bibitem{Drisko97}
Arthur~A. Drisko.
\newblock On the number of even and odd {L}atin squares of order $p+1$.
\newblock {\em Advances in Mathematics}, 128(1):20--35, 1997.
\newblock \href {https://doi.org/10.1006/aima.1997.1623}
  {\path{doi:10.1006/aima.1997.1623}}.

\bibitem{Drisko98}
Arthur~A. Drisko.
\newblock Proof of the {A}lon--{T}arsi conjecture for $n=2^rp$.
\newblock {\em The Electronic Journal of Combinatorics}, 5:Research Paper 28,
  1998.
\newblock \href {https://doi.org/10.37236/1366} {\path{doi:10.37236/1366}}.

\bibitem{Selberg}
Peter~J. Forrester and S.~Ole Warnaar.
\newblock The importance of the {S}elberg integral.
\newblock {\em Bulletin of the American Mathematical Society (N.S.)},
  45(4):489--534, 2008.
\newblock \href {https://doi.org/10.1090/S0273-0979-08-01221-4}
  {\path{doi:10.1090/S0273-0979-08-01221-4}}.

\bibitem{FM}
Benjamin Friedman and Sean McGuinness.
\newblock The {A}lon--{T}arsi conjecture: a perspective on the main results.
\newblock {\em Discrete Mathematics}, 342(8):2234--2253, 2019.
\newblock \href {https://doi.org/10.1016/j.disc.2019.04.018}
  {\path{doi:10.1016/j.disc.2019.04.018}}.

\bibitem{Gessel87}
Ira~M. Gessel.
\newblock Counting {L}atin rectangles.
\newblock {\em Bull. Amer. Math. Soc. (N.S.)}, 16(1):79--82, 1987.
\newblock \href {https://doi.org/10.1090/S0273-0979-1987-15465-6}
  {\path{doi:10.1090/S0273-0979-1987-15465-6}}.

\bibitem{Glynn}
David~G. Glynn.
\newblock The conjectures of {A}lon--{T}arsi and {R}ota in dimension prime
  minus one.
\newblock {\em SIAM Journal on Discrete Mathematics}, 24(2):394--399, 2010.
\newblock \href {https://doi.org/10.1137/090773751}
  {\path{doi:10.1137/090773751}}.

\bibitem{HR}
Rosa Huang and Gian-Carlo Rota.
\newblock On the relations of various conjectures on {L}atin squares and
  straightening coefficients.
\newblock {\em Discrete Mathematics}, 128(1--3):225--236, 1994.
\newblock \href {https://doi.org/10.1016/0012-365X(94)90114-7}
  {\path{doi:10.1016/0012-365X(94)90114-7}}.

\bibitem{Janssen}
Jeannette C.~M. Janssen.
\newblock On even and odd {L}atin squares.
\newblock {\em Journal of Combinatorial Theory, Series A}, 69(1):173--181,
  1995.
\newblock \href {https://doi.org/10.1016/0097-3165(95)90115-9}
  {\path{doi:10.1016/0097-3165(95)90115-9}}.

\bibitem{AT26}
Nils Juenemann.
\newblock The {A}lon--{T}arsi conjecture at orders 26, 94 and 118.
\newblock Preprint, 2026.
\newblock URL: \url{https://hexagonmath.org/pdf/2611.01286v1}.

\bibitem{AT1116}
Nils Juenemann.
\newblock The {A}lon--{T}arsi constants of orders 11 to 16.
\newblock Preprint, 2026.
\newblock URL: \url{https://hexagonmath.org/2611.01511v1}.

\bibitem{Lipshitz89}
L.~Lipshitz.
\newblock {D}-finite power series.
\newblock {\em J. Algebra}, 122(2):353--373, 1989.
\newblock \href {https://doi.org/10.1016/0021-8693(89)90222-6}
  {\path{doi:10.1016/0021-8693(89)90222-6}}.

\bibitem{Procesi}
Claudio Procesi.
\newblock {\em Lie Groups: An Approach through Invariants and Representations}.
\newblock Universitext. Springer, New York, 2007.
\newblock \href {https://doi.org/10.1007/978-0-387-28929-8}
  {\path{doi:10.1007/978-0-387-28929-8}}.

\bibitem{SW12}
Douglas~S. Stones and Ian~M. Wanless.
\newblock How not to prove the {A}lon--{T}arsi conjecture.
\newblock {\em Nagoya Mathematical Journal}, 205:1--24, 2012.
\newblock \href {https://doi.org/10.1215/00277630-1543769}
  {\path{doi:10.1215/00277630-1543769}}.

\bibitem{ATLAS}
{The ATLAS project}.
\newblock Schur--{W}eyl duality, file
  \texttt{MathlibExt/GroupTheory/SchurWeyl.lean} of \texttt{atlas-lean}.
\newblock \url{https://github.com/facebookresearch/atlas-lean}, commit
  \texttt{0536223}, 2026.

\bibitem{mathlib}
{The mathlib Community}.
\newblock The {L}ean mathematical library.
\newblock In {\em Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs (CPP 2020)}, pages 367--381. ACM, 2020.
\newblock \href {https://doi.org/10.1145/3372885.3373824}
  {\path{doi:10.1145/3372885.3373824}}.

\bibitem{Zappa}
Paolo Zappa.
\newblock The {C}ayley determinant of the determinant tensor and the
  {A}lon--{T}arsi conjecture.
\newblock {\em Advances in Applied Mathematics}, 19(1):31--44, 1997.
\newblock \href {https://doi.org/10.1006/aama.1996.0522}
  {\path{doi:10.1006/aama.1996.0522}}.

\end{thebibliography}
\end{document}